\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Binomial moments of Catalan-Larcombe-French numbers under prime dilation},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]
\newcommand{\vp}{v_p}
\newcommand{\Lp}{\mathbb Z_{(p)}}
\newcommand{\ep}{\varepsilon}

\newcommand{\M}{\mathcal M}
\title[Binomial moments under prime dilation]{Binomial moments of Catalan--Larcombe--French numbers under prime dilation}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 30, 2026}
\begin{document}
\begin{abstract}
We study the sum of $\binom nd P_n/16^n$ over $0\le n<N$, where $P_n$ is the $n$th Catalan--Larcombe--French number. Simultaneous multiplication of $d$ and $N$ by an odd prime $p$ changes the sum modulo $p^2$ by the factor $(-1)^{(p-1)/2}4^{-d(p-1)}$. For odd $d$ an exact formula at the centre of a quadratic substitution gives a stronger congruence whose modulus depends on the divisibility of $N$ and a central binomial coefficient. In particular, at length $p^r$ we determine the moment of degree $p^s$ modulo $p^{2(r-s)+2}$ for $0\le s<r$. The case $r=1$, $s=0$ gives one further digit in a congruence of Zhi-Hong Sun. At $p=5$ we determine a further digit for every pair $0\le s<r$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For $n\ge0$ put
\[
 K_n=\binom{2n}{n},\qquad
 S_n=\sum_{k=0}^n\binom nk K_k K_{n-k},\qquad
 P_n=2^n S_n,\qquad T_n=\frac{P_n}{16^n}=\frac{S_n}{8^n}.
\]
Here $P_n$ is the Catalan--Larcombe--French number. This normalization and the convolution, attributed to Jovovi\'c, are recorded by Ji and Sun \cite[(1.4), (1.6)]{JS}. Our binomial moments are
\begin{equation}\label{def}
 F_d(N)=\sum_{n=0}^{N-1}\binom nd T_n\qquad(N\ge1,\ d\ge0).
\end{equation}
All indices are integers. A binomial coefficient with nonnegative upper index is zero outside its usual range. Thus $F_d(N)=0$ for $d\ge N$.

For example $K_0=1$, $K_1=2$, $K_2=6$ give $S_0=1$,
$S_1=4$ and $S_2=6+2\cdot2^2+6=20$. Thus
$T_0=1$, $T_1=1/2$, $T_2=5/16$. The normalization keeps each
$T_n$ integral at every odd prime.

Throughout the paper $p$ is an odd prime. Write $h=(p-1)/2$, $\ep=(-1)^h$, $q=(2^{p-1}-1)/p$, and let $\vp$ be the valuation with $\vp(p)=1$ and $\vp(0)=+\infty$. All congruences are in $\Lp$, the rational numbers whose reduced denominators are prime to $p$.
By Fermat's congruence $q$ is an integer. In particular, for every
integer $m$, including negative $m$, we have
\begin{equation}\label{baseexp}
 2^{m(p-1)}=(1+pq)^m\equiv1+mpq\pmod{p^2}.
\end{equation}
For $m\ge0$ use the binomial expansion, and for $m<0$ invert
the formula at $-m$ using $(1-x)(1+x)=1-x^2$.

Zhi-Hong Sun \cite[Conjecture~4.1]{S20} asked for the first moment at length $p$ and subsequently proved \cite[Theorem~2.1]{S22} that
\begin{equation}\label{sun}
 F_1(p)\equiv p^2(1-\ep)\pmod{p^3}.
\end{equation}
The unweighted sum $F_0(p)$ was evaluated modulo $p^3$ by Mao \cite[Theorem~1.2, (1.6)]{Mao} in response to a conjecture of Zhi-Wei Sun. In particular $F_0(p)\equiv\ep\bmod p^2$.

For higher moments the effect of multiplying the length by $p$ depends on which degree is compared with $d$. We compare $F_d(N)$ with $F_{pd}(pN)$. The sum in \eqref{def} is the coefficient of $y^d$ in $\sum_{n=0}^{N-1}T_n(1+y)^n$, and the differential equation of this polynomial treats odd and even degrees differently. At odd degrees a finite identity isolates a square of the length. A comparison of blocks of $p$ terms then determines the change of the normalized moment. Two short initial blocks of the first moment determine the two coefficients needed to pass to all degrees.

\subsection{Main results}
For $j\ge0$ and $d=2j+1$ put
\[
 u_j=\frac{K_j^2}{16^j},\qquad
 D_d=d^2u_j,\qquad
 w_p(d)=\vp(dK_j),\qquad \M_d(N)=\frac{D_d}{N^2} F_d(N).
\]
In particular $\vp(D_d)=2w_p(d)$. We use the normalization even when $p\mid N$.

\begin{introtheorem}[Odd moments]\label{odd}
For every $N\ge1$ and odd $d\ge1$ one has
\begin{equation}\label{endpoints}
 \M_d(N)=\sum_{a=0}^{(d-1)/2}u_a
 \left(2T_N\binom{N-1}{2a}-T_{N-1}\binom N{2a}\right).
\end{equation}
For every odd prime $p$ these numbers satisfy
\begin{equation}\label{scaled}
 \M_d(N)\in\Lp,\qquad
 \M_{pd}(pN)\equiv\ep\,\M_d(N)\pmod{p^2}.
\end{equation}
\proofto{secodd}
\end{introtheorem}

\begin{introtheorem}[Simultaneous dilation]\label{all}
For an odd prime $p$, $N\ge1$ and $d\ge0$ define
\[
 g_p(N,d)=\begin{cases}
  \max\{0,\vp(N)-w_p(d)\},&d\text{ odd},\\
  0,& d\text{ even}.
 \end{cases}
\]
Then
\begin{equation}\label{dil}
 F_{pd}(pN)\equiv\ep\,4^{-d(p-1)}F_d(N)
 \pmod{p^{\,2+2g_p(N,d)}}.
\end{equation}
\proofto{secall}
\end{introtheorem}

\begin{introcorollary}[Moments of prime-power degree]\label{power}
Let $p$ be an odd prime and $0\le s<r$. Then
\begin{equation}\label{powerformula}
 \frac{F_{p^s}(p^r)}{p^{2(r-s)}}\equiv
 \ep^s\,4^{1-p^s}\bigl(8^{1-p}-\ep^{r-s}4^{p-1}\bigr)
 \pmod{p^2}.
\end{equation}
The quotient belongs to $\Lp$. When $\ep^{r-s}=-1$ we have
\[
 \vp(F_{p^s}(p^r))=2(r-s).
\]
When $\ep^{r-s}=1$ we have
\[
 \vp(F_{p^s}(p^r))=
 2(r-s)+1\quad\Longleftrightarrow\quad p\nmid5q.
\]
If $\ep^{r-s}=1$ and $p\mid5q$, the valuation is at least $2(r-s)+2$.
\proofto{secpower}
\end{introcorollary}

Taking $s=0$ and $r=1$ gives
\[
 F_1(p)\equiv p^2(1-\ep)-(3+2\ep)p^3q\pmod{p^4}.
\]
Its reduction modulo $p^3$ is precisely Sun's theorem \eqref{sun}.

\begin{introtheorem}[The exceptional prime five]\label{five}
For $p=5$ and $0\le s<r$,
\[
 \frac{F_{5^s}(5^r)}{5^{2(r-s)}}\equiv
 \begin{cases}
 25,&s=0,\\
 0,&s\ge1
 \end{cases}
 \pmod{125}.
\]
In particular $v_5(F_1(5^r))=2r+2$, whereas
$v_5(F_{5^s}(5^r))\ge 2(r-s)+3$ when $1\le s<r$.
\par\nobreak\noindent\null\proofto{secfive}
\end{introtheorem}

\subsection{Relation to prior results}
Ji and Sun \cite[Theorems~3.1 and 3.3]{JS} obtained congruences for $S_{np}$ and $S_{mp^r-1}$. The radial congruence $S_{np}\equiv S_n\bmod p^2$ suffices at one endpoint. At the other endpoint we keep the multiplier $32^{n(p-1)}$ modulo $p^2$ and give a calculation valid also at $p=3$.
For the coefficients $u_j$, Liu \cite[Theorem~1.3]{Liu} proved for $p\ge5$ the unweighted congruence
\[
 \sum_{k=0}^{pN-1}u_k\equiv\ep\sum_{k=0}^{N-1}u_k\pmod{p^2}.
\]
We need two different binomial weights on each block. We compute both explicitly. The linear dependence on the upper digit in the expansion of $S_{pa+b}$ is an instance of Straub's Gessel--Lucas congruences \cite[Theorem~1.3]{Straub}. We give its short recurrence proof for the normalization $T_n$. Our contribution concerns the simultaneous dilation of the length and the binomial degree, in particular the additional precision in \eqref{dil}.

\section{Proof strategy and dependencies}
The proofs use only finite sums and formal power series. We include the preliminary identities to make the small prime and the endpoints accessible. The diagram indicates where the two weights in \eqref{endpoints} enter the proof.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 mstep/.style={draw,rounded corners=1pt,align=center,font=\small,inner sep=4pt},
 goal/.style={mstep,thick,fill=black!6},arr/.style={->,line width=.45pt}]
\node[mstep] (r) at (0,0) {Recurrence\\Lemma \ref{rec}};
\node[mstep] (f) at (0,-1.6) {Odd coefficients\\Lemma \ref{coef}};
\node[mstep] (s) at (5,0) {Harmonic sums\\Lemma \ref{harm}};
\node[mstep] (b) at (5,-1.6) {Factorial expansions\\Lemma \ref{block}};
\node[mstep] (t) at (3.4,-3.2) {Endpoints\\Lemma \ref{ends}};
\node[mstep] (c) at (7.5,-3.2) {Weighted blocks\\Lemma \ref{weights}};
\node[goal] (a) at (3.4,-4.8) {Theorem \ref{odd}};
\node[mstep] (d) at (0,-4.8) {Local expansion\\Lemma \ref{local}};
\node[goal] (e) at (3.4,-6.4) {Theorem \ref{all}};
\node[goal] (p) at (7.5,-6.4) {Corollary \ref{power}};
\node[goal] (v) at (10.9,-4.8) {Theorem \ref{five}};
\draw[arr] (b.east) -| (v.north);
\draw[arr] (a.east) -- (v.west);
\draw[arr] (r)--(f);
\draw[arr] (s)--(b);
\draw[arr] (b)--(t);
\draw[arr] (b)--(c);
\draw[arr] (f)--(a);
\draw[arr] (t)--(a);
\draw[arr] (c)--(a);
\draw[arr] (r.west)--++(-.68,0) |- (d.west);

\draw[arr] (d.south) |- (e.west);
\draw[arr] (a)--(e);
\draw[arr] (e)--(p);
\draw[arr] (a.east) -| (p.north);
\end{tikzpicture}
\end{center}
Thin boxes indicate internal steps and shaded boxes indicate main results. Arrows point from inputs to consequences. The block calculations use Lemmas~\ref{harm} and \ref{block} together. The local expansion also uses \eqref{factor} and the first formula of \eqref{tbound}. Corollary~\ref{power} also uses the endpoint formulas and the normalization factor computed in the proof of Theorem~\ref{all}. Theorem~\ref{five} uses the exact formula \eqref{endpoints}, a refinement of the factorial products and a finite binomial identity. None of the cited supercongruences is required as a premise.

\section{The differential equation at the centre}\label{secformal}
\begin{lemma}\label{rec}
With $T_{-1}=0$, for all $n\ge0$ one has
\begin{equation}\label{rech}
 2(n+1)^2T_{n+1}=(3n^2+3n+1)T_n-n^2T_{n-1}.
\end{equation}
Moreover,
\begin{equation}\label{quad}
 \sum_{n\ge0}T_n z^n=U(z(2-z)),\qquad U(x)=\sum_{j\ge0}u_j x^j .
\end{equation}
\end{lemma}
\begin{proof}
The quadratic expression is the generating series form of \cite[(2.1)]{S22}. We verify it from the convolution. We work with formal series over $\Q$ and use $[z^i]$ for the
coefficient of $z^i$, taken as zero when $i<0$ in a power series.
The Laurent polynomial $(2+x+x^{-1})^n=x^{-n}(1+x)^{2n}$ has
constant term $[x^n](1+x)^{2n}=K_n$. Expanding the $n$th power of
the sum of this base and the corresponding base in $y$ gives
\[
 \sum_{k=0}^n\binom nk(2+x+x^{-1})^k(2+y+y^{-1})^{n-k}.
\]
Taking constant terms in the two independent variables gives the
convolution defining $S_n$. Equivalently, the number $S_n$ is the constant term in $x,y$ of
\[
 (4+x+x^{-1}+y+y^{-1})^n .
\]
A constant monomial requires as many choices of $x$ as
of $x^{-1}$ and as many of $y$ as of $y^{-1}$.
Thus the constant term of $(x+x^{-1}+y+y^{-1})^m$ is zero for $m$ odd. For $m=2j$ it is
\[
 \sum_{i=0}^j \frac{(2j)!}{i!^2(j-i)!^2}
 =K_j\sum_{i=0}^j\binom ji^2=K_j^2.
\]
The last equality takes the middle coefficient in $(1+x)^j(1+x)^j$.
Choosing $2j$ terms other than the constant $4$ now yields
\[
 S_n=\sum_{0\le 2j\le n}\binom n{2j}4^{n-2j}K_j^2,\qquad
 T_n=\sum_{0\le 2j\le n}\binom n{2j}2^{-(n-2j)}8^{-2j}K_j^2.
\]
Multiply by $z^n$ and take $m=n-2j$. Each coefficient involves only
finitely many $j$, justifying the interchange of sums. Hence
\[
 \sum_{n\ge0} T_n z^n
 =\sum_{j\ge0}\frac{K_j^2(z/8)^{2j}}{(1-z/2)^{2j+1}}
 =\frac{2}{2-z} U\left(\frac{z^2}{(2-z)^2}\right),
\]
using $\sum_{m\ge0}\binom{m+2j}{2j} t^m=(1-t)^{-2j-1}$.

To compare the last series with \eqref{quad} we derive an
equation determining all coefficients. First
$K_{j+1}/K_j=(2j+2)(2j+1)/(j+1)^2$. Squaring and dividing by
$16$ gives $u_{j+1}/u_j=(j+1/2)^2/(j+1)^2$. Thus
\[
 \mathcal E U=x(1-x)U''+(1-2x)U'-U/4=0.
\]
Indeed the coefficient of $x^j$ on the left is
\[
 \big(j(j+1)+(j+1)\big)u_{j+1}
 -\big(j(j-1)+2j+1/4\big)u_j
 =(j+1)^2u_{j+1}-(j+1/2)^2u_j .
\] Set $B=z(z-1)(z-2)$ and $\mathcal L f=(Bf')'+(z-1)f$. In $\mathcal L(CU(v))$ the coefficients of $U''(v),U'(v),U(v)$ in this order are
\[
 BC(v')^2,\qquad (BCv')'+BC'v',\qquad (BC')'+(z-1)C.
\]
For the two substitutions below these coefficients equal
$\lambda\bigl(v(1-v),\,1-2v,\,-1/4\bigr)$, as seen by inserting the displayed derivatives.
\[
\begin{array}{c|c|c|c|c}
 C & v & C' &v'&\lambda\\ \hline
 2/(2-z)&z^2/(2-z)^2&2/(2-z)^2&4z/(2-z)^3&8z/(2-z)^2\\
 1&z(2-z)&0&2(1-z)&-4(z-1)
\end{array}
\]
For the first row, $1-v=4(1-z)/(2-z)^2$ and
$B=z(1-z)(2-z)$. The three coefficients are respectively
\begin{align*}
 BC(v')^2&=\frac{32z^3(1-z)}{(2-z)^6},\\
 (BCv')'+BC'v'&=\left(\frac{8z^2(1-z)}{(2-z)^3}\right)'
                       +\frac{8z^2(1-z)}{(2-z)^4}
             =\frac{8z(4-4z-z^2)}{(2-z)^4},\\
 (BC')'+(z-1)C&=\left(\frac{2z(1-z)}{2-z}\right)'
                    +\frac{2(z-1)}{2-z}=-\frac{2z}{(2-z)^2}.
\end{align*}
Dividing each expression by the common factor $\lambda$ as rational
functions gives $v(1-v)$, $1-2v$ and $-1/4$. For the second row
$B=v(1-z)$ and $1-v=(1-z)^2$. In this case
\[
 B(v')^2=4(1-z)v(1-v),\qquad
 (Bv')'=\big(2v(1-z)^2\big)'=4(1-z)(1-2v).
\]
The last coefficient is $z-1=-\lambda/4$. Thus in both cases
$\mathcal L(CU(v))=\lambda(\mathcal E U)(v)=0$.
Only substitution into formal power series at arguments with zero
constant term was used.

To extract the recurrence, let $f=\sum_{i\ge0}c_i z^i$ and $c_{-1}=0$.
With $B=z^3-3z^2+2z$ one has
\begin{align*}
 [z^n](Bf')'&=(n+1)\big((n-1)c_{n-1}-3nc_n+2(n+1)c_{n+1}\big),\\
 [z^n](z-1)f&=c_{n-1}-c_n.
\end{align*}
After addition the respective coefficients of $c_{n-1},c_n,c_{n+1}$
are $n^2,-(3n^2+3n+1),2(n+1)^2$. Taking $c_n=T_n$ proves
\eqref{rech}. Since $2(n+1)^2$ is nonzero in $\Q$, the equation
determines the whole series uniquely from $c_0$. Both substitutions
have $c_0=1$, proving \eqref{quad}.
\end{proof}

\begin{lemma}\label{coef}
For every $N\ge1$ and every odd $d\ge1$, identity \eqref{endpoints} holds.
\end{lemma}
\begin{proof}
Write $f_N(z)=\sum_{n=0}^{N-1}T_nz^n$. For $n<N-1$ the coefficient of $z^n$ in $\mathcal L f_N$ vanishes by \eqref{rech}. In degree $N-1$ the missing term is $2N^2T_N$. In degree $N$ only $N^2T_{N-1}$ remains. Thus
\[
 \mathcal L f_N=N^2z^{N-1}(-2T_N+zT_{N-1}).
\]
The truncation is essential here. We translate only the finite
polynomial $f_N$ by $z=1+y$. The binomial theorem gives
\[
 f_N(1+y)=\sum_{n=0}^{N-1}T_n\sum_{i=0}^{n}\binom ni y^i
          =\sum_{i=0}^{N-1}F_i(N)y^i.
\]
Now $B=y^3-y$ and differentiation in $z$ becomes differentiation
in $y$. Applying $\mathcal L$ to $y^i$ gives
\[
 \big(i(y^{i+2}-y^i)\big)'+y^{i+1}
  =\big(i(i+2)+1\big)y^{i+1}-i^2y^{i-1}.
\]
Thus the image is
$(i+1)^2y^{i+1}-i^2y^{i-1}$, with the second term omitted for $i=0$.
In degree $2a$, with $F_{-1}(N)=0$, this gives
\[
 (2a+1)^2F_{2a+1}(N)-(2a)^2F_{2a-1}(N)
 =N^2\left(2T_N\binom{N-1}{2a}-T_{N-1}\binom N{2a}\right).
\]
At $a=0$ this already gives $F_1(N)=N^2(2T_N-T_{N-1})$.
For $d=2j+1$, multiply by $u_a$ and sum from $a=0$ to $a=j$.
The relation $(2a)^2u_a=(2a-1)^2u_{a-1}$ for $a\ge1$ gives
\begin{align*}
 &\sum_{a=0}^j(2a+1)^2u_a F_{2a+1}(N)
   -\sum_{a=1}^j(2a)^2u_a F_{2a-1}(N)\\
 &\quad=\sum_{a=0}^j(2a+1)^2u_a F_{2a+1}(N)
   -\sum_{a=0}^{j-1}(2a+1)^2u_a F_{2a+1}(N)
   =D_dF_d(N).
\end{align*} Division by $N^2$ proves the formula, including $d\ge N$.
\end{proof}

\section{Harmonic sums and the two endpoints}
Put $H_j=\sum_{i=1}^j1/i$, with $H_0=0$. Only the indices $j<p$ occur in harmonic sums reduced modulo $p$.
For $b\ge0$ and an indeterminate $x$, we use the binomial polynomial
$\binom xb=x(x-1)\cdots(x-b+1)/b!$ with $\binom x0=1$.
For negative integral arguments this gives
$\binom{-m}b=(-1)^b\binom{m+b-1}b$ for $m\ge1$. For $0\le b\le h$ set $\Delta_b=H_{2b}-H_b$.

\begin{lemma}\label{harm}
For every odd prime the following congruences hold.
\begin{align}
 H_h&\equiv-2q,\qquad \sum_{a=1}^h(-1)^a/a\equiv-q\pmod p,\label{harm1}\\
 \sum_{b=0}^h u_b&\equiv\ep\pmod{p^2},\label{harm2}\\
 \sum_{b=0}^h u_b\Delta_b&\equiv\ep q,\qquad
 \sum_{b=0}^h u_b H_{2b}\equiv-3\ep q,\qquad
 \sum_{b=1}^h\frac{u_b}{2b}\equiv2q\pmod p.\label{harm3}
\end{align}
\end{lemma}
\begin{proof}
Pairing $a$ and $p-a$ gives $H_{p-1}\equiv0\bmod p$. For $1\le a<p$,
$\binom pa/p=\binom{p-1}{a-1}/a\equiv(-1)^{a-1}/a\bmod p$. The binomial expansion of $(2^p-2)/p$ gives
\[
 2q\equiv\sum_{a=1}^{p-1}\frac{(-1)^{a-1}}a
 =H_{p-1}-H_h\equiv-H_h\pmod p .
\]
The summands of the alternating sum agree modulo $p$ in the same pairs, proving the second part of \eqref{harm1}.

Write $A_b=(-1)^b\binom hb\binom{h+b}{b}$. For $b\le h$,
\[
 A_b=\prod_{i=1}^b\frac{(2i-1)^2-p^2}{4i^2}
 \equiv u_b\pmod{p^2}.
\]
Using $(-1)^b\binom{h+b}b=\binom{-h-1}b$ and taking the coefficient of $x^h$ in $(1+x)^h(1+x)^{-h-1}$ gives $\sum A_b=(-1)^h$, proving \eqref{harm2}.

Modulo $p$ we also have $u_b\equiv\binom hb^2$, by replacing $h$ with $-1/2$ in each binomial. Hence $u_{h-b}\equiv u_b$. Reflection about $p$ gives $H_{2h-2b}\equiv H_{2b}$, and
\[
 H_{h-b}=H_h-\sum_{i=0}^{b-1}\frac1{h-i}
 \equiv H_h+2\sum_{i=0}^{b-1}\frac1{2i+1}
 =H_h+2H_{2b}-H_b\pmod p .
\]
It follows that $\Delta_b+\Delta_{h-b}\equiv-H_h$. The two contributions are equal after the substitution $b\mapsto h-b$,
since the weights are symmetric modulo $p$. This includes the middle
term when $h$ is even. Hence
\[
 2\sum_{b=0}^h u_b\Delta_b\equiv -H_h\sum_{b=0}^h u_b
              \equiv2q\ep\pmod p,
\]
proving the first sum in \eqref{harm3}.

To recover the second, differentiate the polynomial Vandermonde identity
$\sum_{b=0}^h\binom hb\binom{x}{h-b}=\binom{x+h}h$ at $x=h$. This identity holds at all nonnegative integers by taking the
coefficient of degree $h$ in $(1+t)^h(1+t)^x$, hence as a polynomial
identity. For $m\ge j\ge0$, differentiating the product gives
\[
 \left.\frac{d}{dx}\binom xj\right|_{x=m}
    =\binom mj\sum_{i=0}^{j-1}\frac{1}{m-i}
    =\binom mj(H_m-H_{m-j}).
\]
The empty sum for $j=0$ is zero. Substituting $m=h,j=h-b$ on
the left and $m=2h,j=h$ on the right gives
\[
 \sum_{b=0}^h\binom hb^2(H_h-H_b)
 =\binom{2h}h(H_{2h}-H_h).
\]
Thus $\sum u_bH_b\equiv\ep(2H_h-H_{2h})\equiv-4\ep q\bmod p$. Adding the first sum gives the stated second sum.

For the last sum write $A_b(t)=(-1)^b\binom tb\binom{t+b}b$ for integers $t\ge0$ and let $J_t=\sum_{b=1}^t A_b(t)/b$. For $1\le b\le t$ the ratio $A_b(t-1)/A_b(t)=(t-b)/(t+b)$ gives
\[
 J_t-J_{t-1}=2\sum_{b=1}^t\frac{A_b(t)}{t+b}=-\frac2t.
\]
Indeed, adding $b=0$ to the sum on the right gives zero, since
\[
 \sum_{b=0}^t\frac{A_b(t)}{t+b}
 =\frac1t\sum_{b=0}^t\binom tb\binom{-t}b
 =\frac1t\binom0t=0.
\]
Here we used
$\binom{t+b}b/(t+b)=\binom{t+b-1}b/t$ and replaced
$\binom tb$ by $\binom t{t-b}$ in the coefficient convolution.
Since $J_0=0$, summing the differences gives $J_h=-2H_h$.
All the $b$ in $J_h$ are units modulo $p$. We can therefore replace
$A_b(h)$ by $u_b$ and obtain
$\sum_{b=1}^h u_b/(2b)\equiv-H_h\equiv2q\pmod p$.
\end{proof}

\begin{lemma}\label{block}
For $A\ge B\ge0$ the ratio
\begin{equation}\label{factor}
 \binom{pA}{pB}\bigg/\binom AB\ \in 1+p^2\Lp.
\end{equation}
For $a\ge0$ and $0\le b\le h$ we have
\begin{align}
 \frac{K_{pa+b}}{K_aK_b}&\equiv1+2pa\Delta_b\pmod{p^2},\label{kn}\\
 \frac{u_{pa+b}}{u_au_b}&\equiv1+4pa(\Delta_b-q)\pmod{p^2}.\label{un}
\end{align}
For $h<b<p$ we have $u_{pa+b}\equiv0\bmod p^2$.
For all $a\ge0$ and $0\le b<h$,
\begin{equation}\label{high}
 K_{pa+p-1-b}\equiv (2a+1)K_a K_{p-1-b}\pmod{p^2},\qquad
 \frac{K_bK_{p-1-b}}p\equiv-\frac1{2b+1}\pmod p .
\end{equation}
\end{lemma}
\begin{proof}
In $\binom{pA}{pB}=\prod_{i=1}^{pB}(1+p(A-B)/i)$, the multiples of $p$ yield $\binom AB$ exactly. For $0\le r<B$ the remaining factors in the $r$th block give
\[
 \prod_{i=1}^{p-1}\left(1+\frac{p(A-B)}{pr+i}\right)
 \equiv1+p(A-B)\sum_{i=1}^{p-1}\frac1i\equiv1\pmod{p^2}.
\]
Indeed products of two linear terms contain $p^2$, and the factor
$p$ in front of each individual inverse permits reduction of its
denominator modulo $p$. The empty product covers $B=0$. This proves the relative estimate \eqref{factor} even when $\binom AB$ is a nonunit.
For $2b<p$, divide $K_{pa+b}$ by $K_{pa}K_b$ to obtain
\[
 \frac{\prod_{i=1}^{2b}(1+2pa/i)}
      {\prod_{i=1}^b(1+pa/i)^2}
 \equiv1+2pa(H_{2b}-H_b)\pmod{p^2}.
\]
Now \eqref{factor} gives \eqref{kn}. Since $(pa+b)-a-b=a(p-1)$, squaring the ratio in
\eqref{kn} and multiplying by the corresponding power of $16$ gives
\[
 \frac{u_{pa+b}}{u_au_b}
 \equiv(1+4pa\Delta_b)(1-4apq)\equiv1+4pa(\Delta_b-q)\pmod{p^2}
\]
by \eqref{baseexp}. This proves \eqref{un}.

For $h<c<p$ the same product formula with $c$ in place of $b$ includes the single exceptional numerator factor $1+2pa/p=2a+1$. All other factors are $1\bmod p$. In this range $K_c$ contains one factor of $p$. Multiplying back proves $K_{pa+c}\equiv (2a+1)K_aK_c\bmod p^2$, as well as the assertion on $u_{pa+c}$.
Finally put $\ell=b+1$ so $1\le\ell\le h$. Splitting off factors from the large factorials gives
\[
 K_{p-\ell}=K_p\,
 \frac{\left(\prod_{i=0}^{\ell-1}(p-i)\right)^2}
      {\prod_{i=0}^{2\ell-1}(2p-i)}.
\]
Divide by $p$ first. The two factors in the new denominator coming from this division and the index $i=0$ have product $2p^2$. The squared numerator at $i=0$ contributes $p^2$, leaving a factor $1/2$. Using $K_p\equiv2\bmod p$
from \eqref{factor}, we get
\[
 \frac{K_{p-\ell}}p
 =\frac{K_p}{2}\frac{\prod_{i=1}^{\ell-1}(p-i)^2}
                         {\prod_{i=1}^{2\ell-1}(2p-i)}
 \equiv -\frac{(\ell-1)!^2}{(2\ell-1)!}\pmod p.
\]
There are $2\ell-1$ negative signs in the denominator and all
its indices are below $p$. Multiplication by $K_{\ell-1}$ proves \eqref{high}.
\end{proof}

\begin{lemma}\label{ends}
For any integer $N\ge1$ and odd prime $p$,
\begin{align}
 S_{pN}&\equiv S_N,\qquad
 S_{pN-1}\equiv\ep\,32^{N(p-1)} S_{N-1}\pmod{p^2},\label{sbound}\\
 T_{pN}&\equiv 8^{-N(p-1)}T_N,\qquad
 T_{pN-1}\equiv\ep\,4^{N(p-1)}T_{N-1}\pmod{p^2}.\label{tbound}
\end{align}
\end{lemma}
\begin{proof}
In $S_{pN}$ the indices $k=pa$ contribute $S_N\bmod p^2$ by \eqref{factor}. For $k=pa+b$ with $0<b<p$ one factor of $p$ comes from
$\binom{pN}k=(pN/k)\binom{pN-1}{k-1}$.
One of $b$ and $p-b$ exceeds $h$, so a second factor comes from $K_k K_{pN-k}$ by Lemma~\ref{block}.

For $S_{pN-1}$ fix $0\le a<N$ and put $t=N-1-a$. The two central binomials have indices $pa+b$ and $pt+p-1-b$. First,
\begin{equation}\label{pmone}
 \binom{pN-1}{pa+b}\equiv
 (-1)^b\binom{N-1}a(1-pN H_b)\pmod{p^2}\qquad(0\le b<p).
\end{equation}
To see this, write the coefficient as $(-1)^{pa+b}\prod_{i=1}^{pa+b}(1-pN/i)$. The factors with $p\mid i$ multiply to $(-1)^a\binom{N-1}a$. The complete unit blocks contribute $1\bmod p^2$ and the last $b$ terms give $1-pN H_b$.

Write $L_a=\binom{N-1}a K_a K_t$. At $b=h$ we have
$K_h\equiv\ep(1-pH_h)$ from the product for $\binom{p-1}h$, and $\Delta_h\equiv2q\bmod p$.
Here the sign in the binomial coefficient is $(-1)^h=\ep$.
Its factor $1-pN H_h$ gives $1+2pNq$. The two lower central
binomial factors give $K_h^2\equiv1+4pq$, and their corrections
from \eqref{kn} give $1+2p(a+t)\Delta_h\equiv1+4p(a+t)q$.
Since $a+t=N-1$, $2N+4+4(a+t)=6N$. The central term of the
block therefore equals, modulo $p^2$,
\[
 \ep L_a(1+2pNq)(1+4pq)(1+4p(a+t)q)
 \equiv\ep L_a(1+6pNq).
\]
For $b<h$ pair $b$ and $p-1-b$. The signs in \eqref{pmone}
agree because $p-1$ is even. For the smaller digit $b$ the
higher complementary digit is in $K_{pt+p-1-b}$ and supplies
the factor $2t+1$ of \eqref{high}. The opposite choice supplies
$2a+1$. Their common product $K_b K_{p-1-b}$ is
$-p/(2b+1)$ modulo $p^2$. We may therefore omit all other
first-order corrections in this pair. It contributes
\[
 -pL_a \frac{(-1)^b}{2b+1}\big((2t+1)+(2a+1)\big)
 =-2pN L_a\frac{(-1)^b}{2b+1}\pmod{p^2}.
\]
Substituting $i=h-b$ and using \eqref{harm1} gives
\[
 \sum_{b=0}^{h-1}\frac{(-1)^b}{2b+1}
 \equiv-\frac\ep2\sum_{i=1}^h\frac{(-1)^i}{i}
 \equiv\frac{\ep q}2\pmod p.
\]
The whole block contributes $\ep L_a(1+5pNq)\equiv\ep L_a32^{N(p-1)}\bmod p^2$.
Indeed the paired terms sum to $-\ep L_a pNq$, leaving
$6Nq-Nq=5Nq$ as the coefficient of $p$ in the multiplier.
Summing $L_a$ yields $S_{N-1}$, proving \eqref{sbound}. For the
first endpoint $8^N/8^{pN}=8^{-N(p-1)}$, while for the second
\[
 32^{N(p-1)}\frac{8^{N-1}}{8^{pN-1}}
       =(32/8)^{N(p-1)}=4^{N(p-1)}.
\]
This proves \eqref{tbound}.
\end{proof}

\section{Two weighted block sums and odd moments}\label{secodd}
The two terms in \eqref{endpoints} involve adjacent upper indices, which produce different factors on a block. The factors match the two endpoints in \eqref{tbound}.

\begin{lemma}\label{weights}
For $a\ge0$, $N\ge1$ and an odd prime $p$ one has modulo $p^2$
\begin{align}
 \sum_{b=0}^h u_{pa+b}\binom{pN-1}{2pa+2b}
 &\equiv \ep\,8^{N(p-1)} u_a\binom{N-1}{2a},\label{weight1}\\
 \sum_{b=0}^h u_{pa+b}\binom{pN}{2pa+2b}
 &\equiv 4^{-N(p-1)} u_a\binom N{2a}.\label{weight2}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{weight1}, if $2a\ge N$ both sides vanish. Otherwise \eqref{pmone} applies to the upper digit $2a$ and the even digit $2b$. By \eqref{un} the sum is congruent to
\[
 u_a\binom{N-1}{2a}
 \sum_{b=0}^h u_b\big(1+4pa(\Delta_b-q)-pN H_{2b}\big).
\]
For the constant term we need \eqref{harm2} modulo $p^2$.
For the other terms the visible factor $p$ permits \eqref{harm3}
modulo $p$. In detail, the inner sum is
\[
 \ep+4pa(\ep q-q\ep)-pN(-3\ep q)
 =\ep(1+3pNq)\equiv\ep\,8^{N(p-1)}\pmod{p^2}
\]
by \eqref{baseexp}. Thus the term depending linearly on $a$ drops out.

For \eqref{weight2} we may assume $2a\le N$. At $b=0$, \eqref{un} and \eqref{factor} give
$u_a\binom N{2a}(1-4paq)$ modulo $p^2$. If $1\le b\le h$ and $2a<N$, then
\begin{align*}
 \binom{pN}{2pa+2b}
 &=\frac{pN}{2pa+2b}\binom{pN-1}{2pa+2b-1}\\
 &\equiv-\frac{pN}{2b}\binom{N-1}{2a}
 =-\frac{p(N-2a)}{2b}\binom N{2a}\pmod{p^2}.
\end{align*}
The sign is negative by \eqref{pmone}. For $2a=N$ the original coefficient and the last expression are both zero. Because of the factor $p$, it suffices here to replace $u_{pa+b}$ by $u_a u_b$ modulo $p$. The sum becomes
\[
 u_a\binom N{2a}
 \left(1-4paq-p(N-2a)\sum_{b=1}^h\frac{u_b}{2b}\right)
 \equiv u_a\binom N{2a}(1-2pNq)\pmod{p^2}
\]
by \eqref{harm3}. In the last step $-4a-2(N-2a)=-2N$ and
$1-2pNq\equiv4^{-N(p-1)}$ by \eqref{baseexp}. This proves \eqref{weight2}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd}]
Lemma~\ref{coef} proves \eqref{endpoints}. Its right side belongs to $\Lp$ because only powers of two occur in denominators.
Write $d=2j+1$. The last index of the sum for $\M_{pd}(pN)$ is $pj+h$.
Split that sum into blocks $pa+b$. Terms with $b>h$ vanish modulo $p^2$ by Lemma~\ref{block}. Thus every $0\le a\le j$ has exactly the range needed for Lemma~\ref{weights}. By \eqref{tbound}, multiplying \eqref{weight1} by $2T_{pN}$ and \eqref{weight2} by $-T_{pN-1}$ gives a combined contribution
\[
 \ep\,u_a\left(2T_N\binom{N-1}{2a}-T_{N-1}\binom N{2a}\right)
 \pmod{p^2}.
\]
Summing proves \eqref{scaled}, completing Theorem~\ref{odd}.
\end{proof}

\section{From odd moments to arbitrary degrees}\label{secall}

\subsection{Removing the normalization}
For $d=2j+1$, the relative estimate \eqref{un} with $b=h$ gives
\begin{equation}\label{rel}
 R=\frac{D_{pd}}{p^2D_d}=\frac{u_{pj+h}}{u_j}
 \equiv4^{d(p-1)}\pmod{p^2}.
\end{equation}
Indeed $u_h=K_h^2/16^h\equiv(1+4pq)/(1+2pq)\equiv1+2pq\bmod p^2$. Since $\Delta_h\equiv2q\bmod p$, the ratio is congruent to
$(1+2pq)(1+4pjq)\equiv1+2pdq\bmod p^2$. In particular $R$ is a unit, even when $p\mid D_d$.

By Theorem~\ref{odd},
\[
 \frac{D_d}{N^2}
 \left(F_{pd}(pN)-\ep\,4^{-d(p-1)}F_d(N)\right)
 =R^{-1}\M_{pd}(pN)-\ep\,4^{-d(p-1)}\M_d(N)
 \in p^2\Lp .
\]
We used $\M_d(N)\in\Lp$ to replace $R^{-1}$ by its residue. The resulting valuation bound on the difference in parentheses is
\begin{equation}\label{gain}
 2+2\vp(N)-2w_p(d).
\end{equation}
This proves the claimed extra precision when $\vp(N)\ge w_p(d)$. In particular \eqref{dil} holds for $d=1$ at every length. We now use this special case to prove the uniform lower bound of two for every degree.

\begin{lemma}\label{local}
For any odd prime $p$ there exist $V_0,\ldots,V_{p-1}\in\Lp$, independent of $a$, such that for every $a\ge0$ and $0\le b<p$,
\begin{equation}\label{localT}
 T_{pa+b}\equiv T_a(T_b+pa V_b)\pmod{p^2}.
\end{equation}
Also, for every $0\le d\le a$,
\begin{equation}\label{localC}
 \binom{pa+b}{pd}\equiv\binom ad(1+pdH_b)\pmod{p^2}.
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{tbound} the first endpoint gives $V_0=-3q$ by expansion of $8^{-a(p-1)}$. This also works for $a=0$. Put $V_{-1}=0$. For $0\le b\le p-2$, write the recurrence at $n=pa+b$. Reduction of its coefficients to first order in $pa$ gives a formula for $V_{b+1}$, namely
\begin{align*}
 2(b+1)^2 V_{b+1}
 ={}&(3b^2+3b+1)V_b-b^2V_{b-1}\\
 &+(6b+3)T_b-2bT_{b-1}-4(b+1)T_{b+1}.
\end{align*}
To justify the recurrence, let $x=pa$.
The three coefficients in \eqref{rech} expand as
\begin{align*}
 2(x+b+1)^2&\equiv2(b+1)^2+4(b+1)x,\\
 3(x+b)^2+3(x+b)+1&\equiv3b^2+3b+1+(6b+3)x,\\
 -(x+b)^2&\equiv-b^2-2bx\pmod{p^2}.
\end{align*}
After inserting the proposed $T_a(T_i+xV_i)$ at $i=b-1,b,b+1$,
the constant term is the recurrence for $T_b$ multiplied by $T_a$.
The displayed definition of $V_{b+1}$ makes the coefficient of $x$
agree on both sides. It defines a member of $\Lp$ because
$1\le b+1<p$. For $b=0$ the term involving $T_{pa-1}$ has coefficient $-(pa)^2$ and vanishes modulo $p^2$. At all later steps both preceding terms have the required form by induction. The constant terms agree by \eqref{rech} and $2(b+1)^2$ is a unit. No division by $a$ or $T_a$ is involved. This proves \eqref{localT}.
For \eqref{localC}, start with \eqref{factor} and multiply by
\[
 \frac{\binom{pa+b}{pd}}{\binom{pa}{pd}}
 =\prod_{i=1}^b\frac{pa+i}{p(a-d)+i}\equiv 1+pdH_b\pmod{p^2}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{all}]
Define $V=\sum_{b=0}^{p-1}V_b$ and $W=\sum_{b=0}^{p-1}T_bH_b$.
First we need the unweighted value $F_0(p)\equiv\ep\bmod p^2$. To verify it, reduce \eqref{quad} modulo $z^p$. The terms with $h<j<p$ have $p^2\mid K_j^2$, while those with $j\le h$ have degree at most $2h=p-1$. Evaluating the resulting polynomial at $z=1$ gives
\[
 F_0(p)\equiv\sum_{j=0}^h u_j\equiv\ep\pmod{p^2}
\]
by \eqref{harm2}. Before summing over a block, the two factors of
Lemma~\ref{local} multiply, for $d\le a$, to give
\[
 \binom ad T_a
 \left(T_b+paV_b+pdT_bH_b+p^2adV_bH_b\right)\pmod{p^2}.
\]
The last product vanishes. Summing the constant terms gives the
just-computed $F_0(p)$. The two linear terms give $paV$ and $pdW$.
Thus
\begin{equation}\label{linear}
 \sum_{b=0}^{p-1}\binom{pa+b}{pd}T_{pa+b}
 \equiv\binom ad T_a\bigl(\ep+p(aV+dW)\bigr)\pmod{p^2}.
\end{equation}
When $d>a$ both sides are zero.

For $d=1$ subtract the already proved dilation congruence at length $a$ from the one at length $a+1$. For every $a\ge1$ the same block is congruent to
\[
 \ep\,4^{1-p}aT_a\equiv\ep(1-2pq)aT_a\pmod{p^2}.
\]
Together with \eqref{linear} this gives
\[
 aT_a\big(aV+W+2\ep q\big)\equiv0\pmod p.
\]
We use $a=1$ and $a=2$ if $p\ne5$, since $T_1=1/2$, $T_2=5/16$. For $p=5$ take $a=1$ and $a=3$, using $T_3=7/32$. For example $T_3$ is obtained from \eqref{rech} at $n=2$ as
$(19\cdot5/16-4/2)/18=7/32$. In either case both $aT_a$ and the
difference of the two indices are units. If $a_*=2$ or $3$ denotes
the second index, the two equations after division are
\[
 V+W\equiv-2\ep q,\qquad a_*V+W\equiv-2\ep q\pmod p.
\]
Hence $(a_*-1)V\equiv0\pmod p$. Solving gives
\[
 V\equiv0,\qquad W\equiv-2\ep q\pmod p .
\]
It follows that the factor in \eqref{linear} equals
$\ep(1-2pdq)\equiv\ep\,4^{-d(p-1)}\bmod p^2$ for every $d$. Summing over $0\le a<N$ proves the uniform congruence. Combining it with \eqref{gain} proves Theorem~\ref{all}.
\end{proof}

\section{Prime powers, examples and limits}\label{secpower}
In fact Theorem~\ref{all} can be iterated at every length. By \eqref{rel} and $\vp(D_d)=2w_p(d)$, for odd $d$ we have
\[
 2w_p(pd)=\vp(p^2D_dR)=2+2w_p(d).
\]
Hence $g_p(pN,pd)=g_p(N,d)$, also for even $d$ by definition. For $s\ge0$ it follows that
\begin{equation}\label{iterated}
 F_{p^sd}(p^sN)\equiv
 \ep^s4^{d(1-p^s)}F_d(N)\pmod{p^{2+2g_p(N,d)}}.
\end{equation}
Indeed all multipliers are units and the modulus is unchanged. Starting at $s=0$ with an identity, each step adds $-p^id(p-1)$ to the exponent of $4$ at step $i+1$. The sum from $i=0$ to $s-1$ is $d(1-p^s)$.

\begin{proof}[Proof of Corollary~\ref{power}]
Since $w_p(1)=0$, we have $g_p(p^{r-s},1)=r-s$. Take $N=p^{r-s}$ and $d=1$ in \eqref{iterated}. Consequently
\[
 F_{p^s}(p^r)\equiv\ep^s 4^{1-p^s}F_1(p^{r-s})
 \pmod{p^{2(r-s)+2}} .
\]
For $s=0$ this is an equality. Put $L=p^{r-s}$. Theorem~\ref{odd} at $d=1$ gives
$F_1(L)/L^2=2T_L-T_{L-1}$. Iterating \eqref{tbound} from length one, using $T_0=1$ and $2T_1=1$, gives
\[
 2T_L-T_{L-1}\equiv 8^{1-L}-\ep^{r-s}4^{L-1}\pmod{p^2}.
\]
For $c=4,8$, $c^{L-1}=(c^{p-1})^{1+p+\cdots+p^{r-s-1}}\equiv c^{p-1}\bmod p^2$, since the exponent is one modulo $p$ and the base is one modulo $p$. This proves \eqref{powerformula}. Its parenthesis is a unit when $\ep^{r-s}=-1$. Otherwise it is
$(1-3pq)-(1+2pq)=-5pq\bmod p^2$. The factor $\ep^s 4^{1-p^s}$ is always a unit. This proves both valuation statements of Corollary~\ref{power}.
\end{proof}

\subsection{An example at three}
At $p=3$, $N=3$ the first two positive degrees illustrate the difference between the moduli. Here $\ep=-1$ and $F_1(3)=9/8$, $F_2(3)=5/16$. The convolution gives
\[
 (S_0,\ldots,S_8)=(1,4,20,112,676,4304,28496,194240,1353508).
\]
Inserting these values into \eqref{def} gives
\begin{align*}
 F_3(9)+4^{-2}F_1(3)&=\frac{6394383}{524288},\\
 F_6(9)+4^{-4}F_2(3)&=\frac{3163743}{1048576}.
\end{align*}
The two numerators are $3^4\cdot78943$ and $3^2\cdot351527$. The first attains the improved bound in Theorem~\ref{all}. The second shows that an extra factor of $p^2$ for every even degree at lengths divisible by $p$ would be false.

\subsection{Further precision}
At degree zero and length one Mao's congruence supplies the digit modulo $p^3$. Our uniform argument determines two digits of the block multiplier. We now treat the exceptional prime $5$ using the exact odd identity. For $p\ne5$ with $p\mid q$ we retain the lower bound of Corollary~\ref{power}.

\section{The third digit at five}\label{secfive}
Throughout this section $p=5$. We first refine the two endpoint values, then compute the two finite sums multiplying them in \eqref{endpoints}.

\begin{lemma}\label{fiveends}
For $N=5^r$ one has
\[
 (2T_N,T_{N-1})\equiv
 \begin{cases}
 (6,106),& r=1,\\
 (31,6),& r\ge2
 \end{cases}
 \pmod{125}.
\]
\end{lemma}
\begin{proof}
First, for $0\le B\le A$,
\[
 \frac{\binom{5A}{5B}}{\binom AB}\equiv1\pmod{125}.
\]
Indeed in each block of the proof of \eqref{factor}, with $t=5j$, the sum of $(t+i)^{-1}$ over $1\le i\le4$ vanishes modulo $25$. To see this, expand as $i^{-1}-t i^{-2}$, use $H_4=25/12$ and $\sum_{i=1}^4i^{-2}\equiv0\pmod5$. The sum of the products of two distinct inverses over unordered pairs vanishes modulo $5$, being half the difference between the squared sum and the sum of squares. Terms of degree at least three contain $125$. This proves the ratio statement and in particular $K_{5a}/K_a\equiv1\pmod{125}$.

Let $5\mid M$, $M\ge1$. In $S_{5M}$ the multiples of $5$ now give $S_M$ modulo $125$. At every other $k$, the coefficient $\binom{5M}k$ is a multiple of $25$ by the factor $5M/k$, and one of $K_k,K_{5M-k}$ is divisible by $5$ because one low digit exceeds $2$. Hence $S_{5M}\equiv S_M\pmod{125}$.

For $S_{5M-1}$ take $k=5a+b$ with $0\le a<M$, $0\le b<5$ and put $t=M-1-a$. The unit factors of $\binom{5M-1}k$ give
\[
 \binom{5M-1}{5a+b}\equiv
 (-1)^b\binom{M-1}a(1-5MH_b)\pmod{125}.
\]
In fact $25\mid5M$, so each inverse need only be reduced modulo $5$, every full block sums to zero and only the last $b$ terms contribute. To compute $K_{5a+b}/K_{5a}$ set
\[
 U_0(X)=1,\qquad
 U_{b+1}(X)=U_b(X)\frac{2(10X+2b+1)}{5X+b+1}\quad(0\le b<4).
\]
This follows from $K_{j+1}/K_j=2(2j+1)/(j+1)$.
For integral $X$ all the displayed denominators are units. Substituting
\[
 (5X+i)^{-1}\equiv i^{-1}-5Xi^{-2}+25X^2i^{-3}\pmod{125}
 \quad(1\le i\le4)
\]
successively gives the following residues.
\[
\begin{array}{c|l}
 b&U_b(X)\pmod{125}\\\hline
 0&1\\
 1&2+10X+75X^2\\
 2&6+35X+50X^2\\
 3&20+40X\\
 4&70+90X+25X^2
\end{array}
\]
The contribution of this block is congruent to
$\binom{M-1}a K_aK_t$ times
\[
 P=\sum_{b=0}^4(-1)^b(1-5MH_b)U_b(a)U_{4-b}(t).
\]
Only $b=2$ can contribute to the part multiplied by $5M$, since for each other pair one of the $U$ factors vanishes modulo $5$. As $H_2=3/2$ and $U_2(X)\equiv1\pmod5$, this part equals $5M$ modulo $125$. For the part without $5M$ pair $b=0,4$ and $b=1,3$. The three contributions modulo $125$ are
\begin{align*}
 U_4(a)+U_4(t)&\equiv 140+90(a+t)+25(a^2+t^2),\\
 -U_1(a)U_3(t)-U_3(a)U_1(t)&\equiv-80-280(a+t)-800at,\\
 U_2(a)U_2(t)&\equiv36+210(a+t)+300(a^2+t^2)+1225at .
\end{align*}
Thus
\begin{align*}
 P&\equiv96+20(a+t)+75(a^2+t^2)+50at+5M\\
  &\equiv26+100(a^2+a)\pmod{125}.
\end{align*}
For the last line substitute $t=M-1-a$ and use $5\mid M$. Hence $P\equiv1\pmod{25}$. If $5\nmid K_aK_t$, both low digits are at most $2$ and sum to $4$ modulo $5$, so both equal $2$. Then $1-a-a^2\equiv0\pmod5$, giving $P\equiv1\pmod{125}$. In all cases $(P-1)K_aK_t\equiv0\pmod{125}$. Summing proves $S_{5M-1}\equiv S_{M-1}\pmod{125}$.

Iterating down to $S_5=4304$ and $S_4=676$ gives the two endpoint residues before normalization. Finally $8^{100}\equiv1\pmod{125}$ since $(8^4)^{25}\equiv1\pmod{125}$ by the binomial theorem. For $r\ge2$ one has $5^r\equiv25\pmod{100}$. Thus it suffices to compute
\[
 (2\cdot4304\cdot8^{-j},676\cdot8^{1-j})\pmod{125}
 \quad\text{at }j=5,25,
\]
which gives the two stated pairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{five}]
Write $N=5^r$, $d=5^s$ and $j=(d-1)/2$. Put
\[
 X=\sum_{a=0}^j u_a\binom{N-1}{2a},\qquad
 Z=\sum_{a=0}^j u_a\binom{N}{2a}.
\]
Equation \eqref{endpoints} gives the exact identity
\[
 u_j\frac{F_d(N)}{5^{2(r-s)}}=2T_N X-T_{N-1} Z.
\]
For $s=0$ we have $u_j=X=Z=1$. The difference of either pair in Lemma~\ref{fiveends} is $25$ modulo $125$.

Suppose $s\ge1$, put $L=5^{s-1}$ and set $A=\sum_{a=0}^j u_a$. First we compute $A$ by the finite identity
\begin{align}
 1=(-1)^j&=\sum_{a=0}^j\binom ja\binom{-j-1}a
 =\sum_{a=0}^j u_a\prod_{i=1}^a
       \left(1-\frac{5^{2s}}{(2i-1)^2}\right).
 \label{finitefive}
\end{align}
Indeed $j$ is even, and the first sum is the coefficient of $z^j$ in $(1+z)^j(1+z)^{-j-1}$. The product uses
$(j+1-i)(-j-i)=((2i-1)^2-5^{2s})/4$.
Since $2i-1<5^s$, all corrections in the product are divisible by $25$. Only $2i-1=L,3L$ can contribute modulo $125$.

We spell out the digit reduction used for this calculation. Taking coefficients in $(1+z)^{5m+b}\equiv(1+z^5)^m(1+z)^b$ modulo $5$ proves the one-digit binomial rule. Applying it repeatedly, $K_a$ vanishes modulo $5$ if any digit of $a$ exceeds $2$, because at the lowest such digit doubling produces a carry. Otherwise $K_a$ reduces to the product of the $K$ values at the separate digits, and so does $u_a$ since $16\equiv1\pmod5$. In particular $u_j$ is a unit. For a contributing $a=kL+c$ we have $0\le k\le2$, $0\le c\le(L-1)/2$. The sum over the lower digits of their products of $u$ values is
\[
 (u_0+u_1+u_2)^{s-1}\equiv(1+4+1)^{s-1}\equiv1\pmod5.
\]
Exactly $k$ of the odd indices $L,3L$ lie below $2a$. Expanding \eqref{finitefive} to first order therefore gives
\[
 A\equiv1+25\sum_{k=0}^2 u_k
                 \sum_{i=1}^k(2i-1)^{-2}
 \equiv1+25\cdot4=101\pmod{125},
\]
since $1+1/9\equiv0\pmod5$.

For $1\le i\le 2a$ the factors $N/i$ have valuation at least $r-s+1\ge2$. Thus for $a\ge1$
\[
 \binom{N-1}{2a}\equiv1-\sum_{i=1}^{2a}N/i,\qquad
 \binom{N}{2a}\equiv-\frac N{2a}\pmod{125},
\]
using the product expansion and $\binom{N}{2a}=\frac N{2a}\binom{N-1}{2a-1}$. If $r\ge s+2$ this gives $(X,Z)\equiv(101,1)\pmod{125}$. If $r=s+1$, the only indices contributing to the corrections are multiples of $L$. For $a=kL+c$ as above, exactly $2k$ positive multiples of $L$ are at most $2a$, and $L\mid 2a$ holds precisely for $c=0$. Thus
\begin{align*}
 X&\equiv A-25\sum_{k=0}^2u_kH_{2k}\equiv101-25,\\
 Z&\equiv1-25\sum_{k=1}^2u_k/(2k)\equiv1-25\pmod{125}.
\end{align*}
The first sum is $4H_2+H_4\equiv1\pmod5$ and the second is $4/2+1/4\equiv1\pmod5$.
In either case, since $r\ge2$, Lemma~\ref{fiveends} gives
\[
 2T_N X-T_{N-1}Z\equiv31\cdot101-6\equiv0\pmod{125}.
\]
Indeed subtracting $25$ from both $X,Z$ changes the expression by $-25(31-6)$ modulo $125$. Dividing by the unit $u_j$ proves the theorem.
\end{proof}

\section{Code and reproducibility}
The public computational supplement is archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198} \cite{repro}. The scripts and recorded outputs for this article are in \path{III_Dilatacion/}. The finite computations are supplementary and do not certify the general proofs.

The companion script \texttt{verify.py} uses integer binomial coefficients and exact rational arithmetic in the Python standard library. Run \texttt{python3 verify.py} with assertions enabled. It evaluates the defining convolution independently of the recurrence. It compares \eqref{endpoints} with direct sums for $1\le N\le41$ and odd $1\le d\le N+3$. For $p=3,5,7,11,13,17,19$, $1\le N\le25$ and $0\le d\le N$, it checks \eqref{dil} and, at odd degrees, \eqref{scaled}. The prime-power examples have $p^r\le475$. The separate command \texttt{python3 verify\_blocks.py} checks the
intermediate formulas for all ten odd primes at most $31$, including
$840$ coefficient tests and $1\,900$ pairs of weighted blocks.
It builds the $V_b$ from their recurrence and computes both block
constants $V,W$ directly. Run \texttt{python3 five.py} to test Theorem~\ref{five} by the defining binomial moments for $r\le5$, and to check the endpoint blocks separately. These finite checks play no role in the proofs.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted substantially with mathematical exploration, development of arguments, literature search, drafting and computational checks. This manuscript combines human-written and AI-generated text. Some parts have been checked and understood by the authors. Independent human review of the complete proof and formal verification remain pending.

\end{document}